\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The exact grid threshold for embeddings into lp}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dist}{\operatorname{dist}}
\title{The exact grid threshold for embeddings into $\ell_p$}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For an integer $\alpha\ge2$, how many points per axis force a grid in
$\ell_\infty^n$ to require $p$ of order $\log n$ for an embedding into
$\ell_p$ with distortion strictly less than $\alpha$?
We prove that the first such grid has $\alpha+2$ points per axis.
This answers Question~12 of Eskenazis, Mendel and Naor.
More generally, at each fixed positive grid diameter, the optimal
distortion tends to the diameter whenever $2\le p=o(\log n)$.
We compare pairs at distance at most one with pairs at full diameter.
Their probabilities on rectangles differ by a weighted error of order
$1/n$. Rounding scalar coordinates at fixed relative precision transfers
this estimate to distances in $\ell_p$.
\end{abstract}

\section{The threshold}

For positive integers $m,n$, write
\[
 G_{m,n}=\{0,\ldots,m-1\}^n,\qquad
 d(x,y)=\max_{1\le i\le n}|x_i-y_i|.
\]
For a finite metric space $X$ and a real $2\le p<\infty$, let $c_p(X)$
be the infimum of $\dist(f)=\operatorname{Lip}(f)\operatorname{Lip}(f^{-1})$
over injections $f:X\to\ell_p$ into the real sequence space.
Use distortion one for a singleton. Set
\[
 p_\alpha(X)=\inf\{p\ge2:c_p(X)<\alpha\}.
\]
Eskenazis, Mendel and Naor proved a logarithmic lower bound on
$p_\alpha(G_{m,n})$ when $m\ge C\alpha$ for a sufficiently large
universal constant $C$ \cite[Corollary~11]{EMN}. They asked whether
the change from two to logarithmic growth occurs in one step.

\begin{theorem}\label{thm:jump}
For all integers $\alpha\ge2$ and $m,n\ge1$ we have
\begin{align*}
 p_\alpha(G_{m,n})&=2 &&(m\le\alpha+1),\\
 \max\left\{2,\frac{\log n}{25\log\alpha}\right\}
 &\le p_\alpha(G_{m,n})\le
 \max\left\{2,\frac{\log n}{\log\alpha}\right\}
 &&(m\ge\alpha+2).
\end{align*}
\end{theorem}

Thus the threshold in \cite[Question~12]{EMN} is $m_0=\alpha+2$
with $n_0=1$. We count points per axis as in the grid definition
in \cite[Section~1.3]{EMN}, translating the grid by one.
In units of diameter the threshold is $\alpha+1$.
The suggested value $\alpha$ fails in either convention.
Indeed, even at diameter $\alpha$ the strict inequality in the
definition of $p_\alpha$ holds for $p=2$.

To see this, put $D=m-1$. For $D=0,1$ the conclusion follows from
the singleton convention and an equilateral embedding, respectively.
For $2\le D\le\alpha$, form the graph on the $N=m^n$ vertices of
$G_{m,n}$ with an edge for each unordered pair at distance one.
Use orthonormal coordinates indexed by all edges and vertices. Map
each vertex $x$ to
\[
 v_x=\sum_{e\ni x} w_e+\sqrt{N-\deg(x)}\,w_x,
\]
where $w_u$ denotes the coordinate vector indexed by $u$.
All squared norms are $N$. Distinct vertices have inner product
one on edges and zero otherwise. The Lipschitz constant is
$\sqrt{2N-2}$, since all other pairs have distance at least two in
the grid and image distance $\sqrt{2N}$. The inverse Lipschitz
constant is $D/\sqrt{2N}$, attained on a diameter pair.
Thus the distortion is $D\sqrt{1-1/N}<\alpha$.

For the upper bound on $p_\alpha$, the identity into $\ell_p^n$
has distortion at most $n^{1/p}$. Take any real
$p>\max\{2,\log n/\log\alpha\}$ and then take the infimum.

It remains to prove the lower bound. Consider first the smallest
grid to which it applies, of diameter $D=\alpha+1$. Normalize the embedding
to have Lipschitz constant exactly one. If its distortion is less
than $\alpha$, every pair at distance $D$ must map to a pair at
distance greater than $1+1/\alpha$. Pairs at distance at most one
stay within distance one. We will choose a distribution on each
kind of pair and show that for small $p$ the two $L_p$ norms of
the image distance cannot be this far apart.

\section{Two laws on pairs of grid points}

We now allow any $D,n\ge1$ and put $X=G_{D+1,n}$. Start with
two random vertices of the same unit cube. In one randomly chosen
coordinate move them to the same end of the grid or to opposite
ends. The two choices give very different distances, but the next
lemma shows how little they differ on any rectangle.

Choose independently and uniformly
\[
 e\in\{0,\ldots,D-1\}^n,\qquad b,b'\in\{0,1\}^n.
\]
Write $\mu$ for the law of $e+b$. For a vector $z$, let $z[i:t]$
denote replacement of its $i$th coordinate by $t$.
Independently choose a uniform $i\in\{1,\ldots,n\}$ and a uniform
$t\in\{0,D\}$. Define the short and long laws $S,L$ of $(x,y)$ by
\[
 x=(e+b)[i:t],\qquad
 y=\begin{cases}
 (e+b')[i:t] &\text{under }S,\\
 (e+b')[i:D-t] &\text{under }L.
 \end{cases}
\]
The two laws have the same first marginal and the same second
marginal. We use $\mu$ as an auxiliary measure. Under $S$ we have
$d(x,y)\le1$, while under $L$ we have $d(x,y)=D$.

\begin{lemma}\label{lem:rectangles}
For any $A,B\subseteq X$,
\[
 |S(A\times B)-L(A\times B)|
 \le\frac{D^2}{n}\big(\mu(A)+\mu(B)\big).
\]
\end{lemma}

\begin{proof}
For $h:X\to\R$ put
\[
 H_i^h(e,t)=\E_b h((e+b)[i:t]),\qquad
 \Delta_i^h(e)=H_i^h(e,D)-H_i^h(e,0).
\]
Here $H_i^h$ ignores the value of $e_i$.
The adjacent differences satisfy
\[
 R_i^h(e)=H_i^h(e,e_i+1)-H_i^h(e,e_i)
 =2\E_b(2b_i-1)h(e+b).
\]
For each fixed $e$ the functions $2b_i-1$ of $b$ are orthonormal.
Expanding the nonnegative mean square of
$h(e+b)-\frac12\sum_i R_i^h(e)(2b_i-1)$ gives
$\sum_i R_i^h(e)^2\le4\E_b h(e+b)^2$.
Now $\Delta_i^h(e)=\sum_{s=0}^{D-1}R_i^h(e[i:s])$. By Cauchy--Schwarz
and uniformity of $e_i$,
\begin{equation}\label{eq:tel}
 \sum_i\E_e\Delta_i^h(e)^2
 \le D^2\sum_i\E_e R_i^h(e)^2
 \le 4D^2\E_\mu h^2.
\end{equation}
Conditional independence of $b,b'$ given $e,i,t$ yields
\[
 \E_S h(x)g(y)-\E_L h(x)g(y)
 =\frac{1}{2n}\sum_i\E_e\Delta_i^h(e)\Delta_i^g(e).
\]
Use $2|uv|\le u^2+v^2$ and \eqref{eq:tel} with
$h=\mathbf 1_A$ and $g=\mathbf 1_B$.
\end{proof}

\section{Comparing real powers}

A scalar coordinate can take values on many different scales.
For two values of very different magnitude, the $\ell_p$ norm
of the pair approximates the absolute value of their difference.
Its $p$th power is a sum of two terms, one for each marginal.
These terms cancel when comparing the two laws. We will use
rectangles only for pairs of nearby scales.

Fix a real $p\ge2$ and an integer $K\ge2$. Put $r=1+1/K$ and $M=4K^2+2$.
For $a\ne0$, round $|a|$ down to the largest power $r^k$,
$k\in\mathbb Z$, that is at most $|a|$, and restore the sign to
obtain $\rho(a)$. Put $\rho(0)=0$. Call two rounded values $u,v$
comparable if both are nonzero and $1/K\le |u/v|\le K$.
Each nonzero rounded value has at most $M$ comparable values,
including both signs, since $r^{K^2}\ge 1+K$.
For $u=\rho(a),v=\rho(b)$ define $q(a,b)\ge0$ by
\[
 q(a,b)^p=
 \begin{cases}
 |u-v|^p &\text{if $u,v$ are comparable},\\
 |u|^p+|v|^p &\text{otherwise}.
 \end{cases}
\]
Then
\begin{equation}\label{eq:round}
 \big|q(a,b)-|a-b|\big|\le\frac3K(|a|+|b|).
\end{equation}
Indeed, replacing $a,b$ with $u,v$ changes their distance by at most
$(|a|+|b|)/K$. In the second case both $q(a,b)$ and $|u-v|$ lie
between $\max\{|u|,|v|\}-\min\{|u|,|v|\}$ and $|u|+|v|$.
The length of this interval is at most $2\max\{|u|,|v|\}/K$.

\begin{lemma}\label{lem:scalar}
For any $f:X\to\R$ and any real $p\ge2$,
\[
 \left|\E_L q(f(x),f(y))^p-\E_S q(f(x),f(y))^p\right|
 \le\frac{2D^2M}{n}(2K)^p \E_\mu|f|^p.
\]
\end{lemma}

\begin{proof}
Write $A_u=\{x:\rho(f(x))=u\}$.
Subtract $|\rho(f(x))|^p+|\rho(f(y))|^p$ from the integrand
under both laws. The equal marginals cancel its contribution.
Only rectangles $A_u\times A_v$ with comparable indices contribute.
On such a rectangle the remaining integrand is constant, of magnitude
\[
 \big||u-v|^p-|u|^p-|v|^p\big|
 \le (|u|+|v|)^p\le(2K)^p\min\{|u|^p,|v|^p\}.
\]
By Lemma~\ref{lem:rectangles} this rectangle contributes at most
\[
 \frac{D^2}{n}(2K)^p
 \big(|u|^p\mu(A_u)+|v|^p\mu(A_v)\big)
\]
to the absolute difference. Sum over ordered pairs of indices with
nonempty classes. Each index occurs at most $M$ times in each
position, and $\sum_u |u|^p\mu(A_u)\le\E_\mu|f|^p$.
\end{proof}

\begin{proposition}\label{prop:dist}
For all integers $D,n\ge1$, $K\ge2$ and real $p\ge2$,
\[
 c_p(G_{D+1,n})\ge
 \frac{D}{1+12D/K+2KD\big(2D^2(4K^2+2)/n\big)^{1/p}}.
\]
\end{proposition}

\begin{proof}
Translate and rescale an arbitrary embedding $F=(f_j)_j$ so that
$F(0)=0$ and $\operatorname{Lip}(F)=1$. Then $\norm{F(x)}_p\le D$.
Set
\[
 Q(x,y)=\left(\sum_j q(f_j(x),f_j(y))^p\right)^{1/p}.
\]
By \eqref{eq:round} and the triangle inequality in $\ell_p$,
\[
 \big|Q(x,y)-\norm{F(x)-F(y)}_p\big|
 \le\frac3K\big(\norm{F(x)}_p+\norm{F(y)}_p\big)\le\frac{6D}K.
\]
In particular $Q$ is finite. Summing Lemma~\ref{lem:scalar}
over $j$, first over finitely many coordinates and then passing
to the limit in the nonnegative sums, gives
\[
 \E_L Q^p\le \E_S Q^p+\frac{2D^2M}n(2KD)^p.
\]
Under $L$ the image distance is at least $D/\dist(F)$,
and under $S$ it is at most one. Consequently
\begin{align*}
 \frac{D}{\dist(F)}
 &\le\frac{6D}K+(\E_L Q^p)^{1/p}\\
 &\le\frac{6D}K+(\E_S Q^p)^{1/p}
       +2KD\left(\frac{2D^2M}n\right)^{1/p}\\
 &\le 1+\frac{12D}K+2KD\left(\frac{2D^2M}n\right)^{1/p}.
\end{align*}
Taking the infimum of the resulting lower bound on $\dist(F)$
proves the proposition.
\end{proof}

For fixed $D\ge1$ and $2\le p=p(n)=o(\log n)$, the last term of
the denominator tends to zero for every fixed $K$. Letting $K$
increase then gives $\liminf_n c_{p(n)}(G_{D+1,n})\ge D$.
Mapping the vertices to distinct coordinate vectors gives the
matching upper bound $D$ for every $n$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:jump}]
Suppose $m\ge\alpha+2$ and $c_p(G_{m,n})<\alpha$.
Restrict to $G_{D+1,n}$ with $D=\alpha+1$, so
$c_p(G_{D+1,n})<\alpha$. Put $K=32\alpha D$ and $M=4K^2+2$.
By Proposition~\ref{prop:dist},
\[
 1+\frac1\alpha=\frac D\alpha
 <1+\frac{12D}K+2KD\left(\frac{2D^2M}n\right)^{1/p}.
\]
Since $12D/K<1/(2\alpha)$, this implies
\[
 n<2D^2M(4K\alpha D)^p
 \le\left(4K\alpha D\sqrt{2D^2M}\right)^p.
\]
As $D\le2\alpha$, $K\le64\alpha^2$ and $\sqrt{2M}\le4K$,
the base on the right is at most
$16K^2\alpha D^2\le2^{18}\alpha^7\le\alpha^{25}$.
Thus every admissible $p$ exceeds $\log n/(25\log\alpha)$.
Taking the infimum yields the asserted weak inequality.
\end{proof}

\paragraph{Verification.}
The Lean~4 project proves the threshold in both conventions,
including uniqueness, with a positive constant in the logarithmic
lower bound. The explicit factor $1/25$ and the limit for fixed
diameter are proved here only.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}